\documentclass[12pt,oneside]{article}
\usepackage[a5paper,hmargin=21mm,top=21mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfauthor={David Ganz},pdftitle={Periodic interpolation for integer lattice equations}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\J}{\mathcal J}

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\sat}{\operatorname{sat}}

\newcommand{\dd}{\mathbb Z^d}
\newcommand{\eq}[1]{\begin{equation*}#1\end{equation*}}
\allowdisplaybreaks
\title{Periodic interpolation for integer lattice equations}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
For a finite system of integral convolution equations on a lattice with periodic right hand sides, every finite part of every bounded integer solution occurs in a periodic integer solution. A common period can be computed before the right hand sides or the prescribed values are known. This gives affirmative answers to the signed integer questions of Greenfeld and Tao. We determine the entire lattice of attainable observations, including its integral index, and construct a linear choice of periodic extensions on it. The proof uses dilation on scalar combinations of the unknowns, a projection along subtori, and finite quotients of modules over Laurent rings. A finite quotient retains the divisibility data lost by rational interpolation. Values away from the prescribed sites may grow or change sign.
\end{abstract}
\tableofcontents

\section{The interpolation problem}
An interval of length two covers every integer exactly once if its starting points are the even integers. Its covering equation is
\eq{a(v)+a(v-1)=1.}
The right side has period one. An integer solution must break this symmetry. Over the rationals one may set $a=1/2$, but no rounding of this constant by a translation invariant rule can give the desired solution. Even this small example separates two tasks in the periodicity problem. One must find enough periodic directions in the homogeneous equation, and one must use them to correct denominators.

Now let several types of pieces act together, allow signed weights, and specify a different linear combination of the coverings in each of several channels. For integers $d,n,m\geq 1$ let $f_{ij}:\dd\to\Z$ have finite support. Write
\begin{equation}\label{system}
 (Fa)_i(v)=\sum_{j=1}^n\sum_{u\in\dd}
 f_{ij}(u)a_j(v-u)=g_i(v).
\end{equation}
The entries of $a$ are functions $\dd\to\Z$. Bounded means bounded on the whole lattice in every entry. The bound is existential. An $N$-periodic function is invariant under $N\dd$, where $N$ is a positive integer. A function is periodic if it is $N$-periodic for some $N$. This agrees with invariance under a finite-index subgroup, since the exponent of the finite quotient supplies such an $N$.

We regard an $N$-periodic target as a vector of $mN^d$ integers in a fixed ordering. A window $W$ is a finite subset of $\{1,\ldots,n\}\times\dd$. Its restriction map is denoted by $a|_W$. The empty window is allowed.

\begin{thm}[Uniform interpolation]\label{main}
Given $F,N,W$, one can compute a positive multiple $M$ of $N$ and a basis for a subgroup
\eq{L\ \subseteq\ \Z^{mN^d}\oplus\Z^W}
with the following properties.
\begin{enumerate}
\item A pair $(g,w)$ belongs to $L$ exactly when \eqref{system} has a bounded integer solution with $a|_W=w$.
\item Every pair in $L$ has such a solution of period $M$. A homomorphism from $L$ to the group of $M$-periodic integer arrays choosing these solutions is computable.
\item One can compute a constant $C$ depending only on the given data such that this choice satisfies
\eq{\|a\|_\infty\leq C\max(\|g\|_\infty,\|w\|_\infty).}
\end{enumerate}
Use zero for the norm of the empty restriction.
\end{thm}

Enlarging $W$ may require a new period. Increasing the magnitudes in a fixed $W$ never requires changing the computed period. The extension is linear on the lattice of attainable pairs. There need be no integral linear extension of this rule to the ambient coordinate lattice.

\begin{cor}\label{green}
For $d=2$ there is an algorithm deciding existence of a bounded integer solution of $f*a=g$ for every finitely supported integer $f$ and periodic integer $g$. In every dimension existence implies existence of a periodic integer solution.
\end{cor}
\begin{proof}
Take one row, one column and $W=\varnothing$. Membership in a subgroup given by a finite basis is decidable by integer row and column operations. The second assertion follows from part 2.
\end{proof}

These are Questions 1.11 and 1.12 of Greenfeld and Tao \cite{variants}, respectively. In the second question we read periodicity in the dimension of the given equation. The displayed conclusion on page 6 of the preprint uses $\Z^2$ after posing the equation on $\dd$. The surrounding discussion and the comparison with their Theorem 1.8 specify the higher-dimensional problem.

The distinction between the two questions is significant. For a fixed finite alphabet, nonexistence has a finite certificate by compactness. Periodic existence can be searched independently. For an unspecified bound, a failed search in one alphabet gives no certificate for the next alphabet. Even in dimension two the periodicity theorem of \cite[Theorem 1.8]{variants} alone leaves a genuine algorithmic issue. Here the criterion for stopping the search will be equality of two explicitly presented lattices.

\subsection{What a window adds}
Take a solution of a homogeneous equation, mark one occurrence of each of several finite patterns, and ask for a single periodic solution containing the marked occurrences in precisely their original relative positions. This is the homogeneous case of Theorem~\ref{main}. It includes marks of value zero. Thus one can require a large annulus of zeros around an occurrence if the initial solution has that annulus.

For the inhomogeneous problem, let $X_g$ be the set of bounded signed integer solutions, with the topology induced from the product of discrete copies of $\Z$. Let $P_g$ be its periodic members. The theorem gives
\eq{X_g\subseteq\overline{P_g}}
where closure is taken in the full product. The reverse inclusion can fail because bounds may escape to infinity. We will characterize the closure, including its unbounded points.

A different request would be to reproduce a pattern while respecting a finite alphabet everywhere. Even a window of size zero would then ask for a periodic point in a specified symbolic system. In high dimensions this fails for indicator functions by the counterexample of Greenfeld and Tao \cite{counter}. Our extensions preserve arbitrary integer values on specified sites and solve every equation everywhere. They impose no global range constraint beyond boundedness.

\subsection{A second formulation}
Write $U^v a(t)=a(t+v)$ for shifts. Put
\eq{R=\Z[x_1^{\pm1},\ldots,x_d^{\pm1}],\qquad
x^v=\prod_i x_i^{v_i}.}
We also use $F$ for the matrix with entries
\eq{F_{ij}(x)=\sum_u f_{ij}(u)x^{-u}.}
Then $Fa$ in \eqref{system} is precisely $F(U)a$. A row $P\in R^n$ is a finite linear observation. It returns the integer $(P(U)a)(0)$. We also consider its translates, since a family of identities at all sites is the same as the corresponding family of identities at zero for every translated row.

Let $\mu_\infty$ denote the complex roots of unity and put $T=(\C^\times)^d$. Define
\begin{equation}\label{jdef}
\J=\{P\in R^n:\ P(z)\in\mathrm{row}_{\C} F(z)
\text{ for all }z\in\mu_\infty^d\}.
\end{equation}
This is an $R$-submodule containing the rows of $F$. It is saturated over $\Z$, meaning that $kP\in\J$ with $k$ a nonzero integer implies $P\in\J$. We write $\J^\perp$ for all integer arrays, with no boundedness hypothesis, killed by every row of $\J$ at every site.

\begin{thm}[Closure and identities]\label{closure}
Let $X$ and $P_{\rm per}$ be the bounded and periodic integer solutions of $F(U)a=0$. Then
\eq{\overline{P_{\rm per}}=\overline X=\J^\perp.}
A row vanishes on $X$ if and only if it belongs to $\J$. Membership in $\J$ is decidable.
\end{thm}

The homogeneous result underlying both theorems will work for any finite list of observations, with a common period even for values obtained from unbounded members of $\J^\perp$. The additional force comes from the distinction between a rational span and an integral subgroup inside it.

\section{Related results and the proof strategy}
\subsection{Periodicity and dilation}
Bhattacharya \cite{bh} proved periodic existence for translational monotilings in the plane. Greenfeld and Tao \cite{structure} developed a structural theory of lattice tilings, including periodicity in dimension two and quantitative results. Their negative result \cite{counter} rules out extrapolating periodic existence for indicator functions to arbitrary dimensions. The plane result for periodic levels in \cite[Theorem 1.9]{variants} is stronger than signed periodic existence as regards the allowed output alphabet when the input is an indicator. Our theorem does not give that result.

The closest homogeneous existence statement is \cite[Theorem 1.3 and Corollary 1.5]{variants}. For a single kernel it treats nonzero bounded integer solutions on finitely generated abelian groups and decidability. The condition of being nonzero can be witnessed at one unspecified site. Translation brings it to the origin. Specifying the \emph{value} there asks for the image subgroup of evaluation, and specifying a window asks for its simultaneous analogue. A rank calculation over $\C$ gives only part of that information.

The common algebraic mechanism in these works is dilation. See \cite[Proposition 3.1]{bh}, \cite[Lemma 3.1]{structure} and the treatment for measurable actions in \cite{measurable}. We give the short congruence proof because the scalar to which it is applied changes during the argument. In a coupled system, raising a row equation to a prime power does not yield a dilated equation for the same vector. We use the annihilators of a scalar \emph{output} of the vector system.

\subsection{Configurations and Laurent ideals}
Kari and Szabados \cite{ks} study annihilators of finitary integral configurations in connection with Nivat's conjecture. The passage from a polynomial relation to equations involving differences of monomials is central in that theory. Herva and Kari \cite{hk} study decompositions into configurations having periods in individual directions. For the present purpose, a sum of such configurations would still require compatibility with the original coupled equations and with integrality on overlapping sites.

Our use of scalar annihilators has two stages. Dilation restricts their common zero set to a finite union of translated subtori. On one such translate we obtain an actual eigenrelation after applying a separating polynomial. This second step removes multiplicities in the directions normal to the translate. It is performed on bounded sequences at every site. The conclusion will be strong enough to retain exceptional patterns that could disappear under averaging over a large box.

\subsection{Torsion and finite quotients}
The structure of torsion points on algebraic tori is classical. Laurent's theorem \cite{laurent} gives the general context. We need an effective cover for equations with rational coefficients. Mann's bound \cite{mann} on irredundant vanishing sums supplies an elementary algorithm. For algorithms designed around maximal cosets see Aliev and Smyth \cite{as}. Overlaps and redundant cosets are harmless here. It is important to cover the lower rank strata as well as the largest ones.

There is also a connection with periodic points of algebraic actions. Kitchens and Schmidt \cite{ksch} and Schmidt \cite{schmidt} develop the compact group setting. Finite quotients of modules provide the separation property used below. The dual variables in our interpolation problem take their values in the discrete group $\Z$. Passing first to characters with values in $\Q/\Z$ is convenient, but a periodic character need not lift to a periodic integer functional on a general module. We construct a particular ambient module where the lift to rationals is automatic. Congruences then enforce integer values on its relevant submodule.

\subsection{Organization}
First we prove that a bounded integer solution kills $\J$ by projecting along the lattice of equations of one torsion coset. Then we embed the quotient $R^n/\J$ in a finite direct sum $B$ of cyclotomic Laurent rings. Periodic quotients of $B$ retain any prescribed finite set of its additive basis elements as part of a basis.

Write $A$ for the embedded image. We interpolate on a finite part of $A$ by retaining a finite torsion subgroup in a finite quotient of $B/A$. A separate algorithm computes the attainable lattice without computing generators for arbitrary submodules of $R^n$. Finally we make the target coordinates of the original problem into additional unknowns on a coarser lattice. This preserves uniformity in the target.

\section{The scalar zero set}
Write $R_{\C}=\C[x_1^{\pm1},\ldots,x_d^{\pm1}]$. The annihilator of a scalar configuration $Y:\dd\to\C$ is
\eq{I_Y=\{L\in R_{\C}: L(U)Y=0\}.}
Here zero means zero everywhere. Common zeros of this ideal are taken in $T$. We use the Nullstellensatz in the elementary form
\eq{I(V(I_Y))=\sqrt{I_Y}.}
It follows from the ordinary polynomial version by introducing inverse variables and the equations $x_i y_i=1$. In particular a nonzero $Y$ has a nonempty zero set since the identity operator does not kill it.

\subsection{Monomial coordinates}
A torsion coset will mean a set which in some monomial coordinates $y_i=x^{u_i}$ has the form
\begin{equation}\label{coset}
 y_1=\xi_1,\ldots,y_s=\xi_s
\end{equation}
with each $\xi_i$ a root of unity. Here $u_1,\ldots,u_d$ is a basis of $\dd$. The inverse transformation is again given by monomials. We include the cases $s=0$ and $s=d$.

\begin{lem}\label{monomial}
A finite system of monomial equations with roots of unity on the right has solution set a computable finite union of torsion cosets. Each such coset is irreducible, its ideal is generated by the displayed binomials $y_i-\xi_i$, and its torsion points are Zariski dense.
\end{lem}
\begin{proof}
Form the matrix of row exponents. Unimodular row operations replace equations by products of their integral powers, acting in the same way on the constants. These operations are reversible. Unimodular column operations change coordinates in $T$. Smith reduction leaves a list of equations
\eq{y_i^{h_i}=\eta_i,\qquad h_i>0,}
and possible conditions $1=\eta$ from zero rows. Failure of a constant condition gives the empty union. Every $h_i$-th root of a root of unity is torsion. Make all choices for the constrained coordinates.

Substitution in the quotient by the displayed binomials leaves a Laurent polynomial ring in the remaining variables. This is a domain. A Laurent polynomial vanishing whenever all free coordinates are roots of unity vanishes identically. Indeed, fix all but one coordinate at torsion values and clear negative powers in the remaining variable. The resulting polynomial has infinitely many roots. Its coefficients vanish at all torsion choices of the other variables and induction finishes. This also verifies the ideal assertion.
\end{proof}

\subsection{Integral generators}
\begin{lem}\label{generators}
If $Y$ takes integer values then $I_Y$ has a finite generating set consisting of integral Laurent polynomials.
\end{lem}
\begin{proof}
Fix a finite support $D\subset\dd$. The coefficient vector of an annihilator on this support is perpendicular to every vector
\eq{(Y(t+u))_{u\in D},\qquad t\in\dd.}
A finite selection spans their complex span. The resulting equations are integral and Gaussian elimination gives a rational basis of the kernel, which we can rescale to integral vectors. Thus every annihilator is a complex linear combination of integral ones supported in its own finite support. The Laurent ring is Noetherian, being a localization of a polynomial ring over a field. Finitely many of the integral annihilators generate the ideal.
\end{proof}

This argument is existential. Determining the annihilator of an array given by an arbitrary rule would be a different input problem. The algorithm below only uses the explicit matrix $F$.

\begin{lem}[Dilation]\label{dilate}
Let $Y$ be bounded and integer valued. Suppose $L\in R$ kills $Y$. If every prime factor of the positive integer $u$ exceeds $\|L\|_1\|Y\|_\infty$ then $L(U^u)Y=0$. The notation replaces each $U^v$ by $U^{uv}$.
\end{lem}
\begin{proof}
Assume $L(U^b)Y=0$. For a prime $p$ as in the statement, in the Laurent ring modulo $p$ one has
\eq{L(x^{bp})=L(x^b)^p.}
This follows from Frobenius on commuting monomials and the identity on prime field coefficients. Hence $L(U^{bp})Y$ is divisible by $p$ at each site. Its absolute value is at most $\|L\|_1\|Y\|_\infty<p$, so it is zero. Start with $b=1$ and iterate, allowing repetitions.
\end{proof}

\begin{prop}\label{scalar}
For every bounded integer $Y$, the variety $V(I_Y)$ is a finite union of torsion cosets.
\end{prop}
\begin{proof}
Choose integral generators by Lemma~\ref{generators}. Let $q$ be the product of all primes at most the largest bound of Lemma~\ref{dilate} for these generators. Use the empty product if appropriate. Each integer $1+kq$ for $k\geq0$ is coprime to $q$. Thus for $\alpha\in V(I_Y)$ and a generator $L=\sum c_v x^v$,
\eq{\sum_v c_v\alpha^v(\alpha^{qv})^k=0
\quad(k\geq0).}
Group by the distinct nonzero complex numbers $\alpha^{qv}$. Taking as many consecutive equations starting at zero as there are groups gives a Vandermonde matrix with nonzero determinant. For each group $D$ we obtain
\eq{\sum_{v\in D} c_v\alpha^v=0.}
Choose $v_D\in D$. Impose on a variable point $z$ the equations
\eq{z^{v-v_D}=\alpha^{v-v_D}\qquad(v\in D).}
The constants have order dividing $q$. Each block sum at $z$ is its value at $\alpha$ multiplied by $z^{v_D}/\alpha^{v_D}$, hence zero. Impose these equations for all generators simultaneously. Their solution set contains $\alpha$ and lies inside $V(I_Y)$. Only finitely many partitions and constants are possible, independently of $\alpha$. Apply Lemma~\ref{monomial}. The zero ideal permits the whole torus and the unit ideal gives the empty set.
\end{proof}

\section{Pointwise detection by torsion rows}
The preceding proposition concerns a scalar. For a vector solution, taking the union of the zero sets attached to its coordinates could lose the cancellations that force a row identity. We instead attach the variety to the particular scalar whose vanishing we want to prove.

\subsection{Removing normal multiplicities}
\begin{lem}\label{boundedpower}
Suppose $Z$ is bounded, $u\in\dd$, $|\xi|=1$ and $(U^u-\xi)^kZ=0$ for a positive integer $k$. Then $(U^u-\xi)Z=0$.
\end{lem}
\begin{proof}
At any site $t$ form $b_j=\xi^{-j}Z(t+ju)$ for $j\in\Z$. Its $k$-th forward difference is zero. If $k\geq2$ its $(k-1)$-st difference is constant. A nonzero constant would make the preceding difference unbounded by summation, whereas every finite difference of $b$ is bounded. Decrease $k$ until the first difference is zero. Evaluate at $j=0$.
\end{proof}

\begin{lem}\label{isolate}
Let $Y$ be nonzero, bounded and integral. Choose a maximal coset $C$ among the distinct cosets in Proposition~\ref{scalar}. There is $S\in R_\C$ such that $Z=S(U)Y$ satisfies
\begin{enumerate}
\item $L(U)Z=0$ for every $L$ vanishing on $C$,
\item $\Delta(U)Z\ne0$ for every $\Delta$ not identically zero on $C$.
\end{enumerate}
\end{lem}
\begin{proof}
For each other coset choose a defining binomial vanishing on it but not identically on $C$. This is possible since it does not contain $C$. Their product $S$ is nonzero on a dense open part of $C$ by irreducibility. Use $S=1$ when $C$ is alone.

For a defining binomial $D=x^u-\xi$ of $C$, the product $DS$ vanishes on $V(I_Y)$. The Nullstellensatz gives $(DS)^k\in I_Y$. Apply Lemma~\ref{boundedpower} to $S(U)^kY$. This only removes powers of $D$, and leaves a possible power of $S$. To use one separator for all binomials, replace $S$ by $S^b$ where $b$ is the largest such $k$, or one if there are no binomials. Every defining binomial now kills $Z$, which proves the first assertion by Lemma~\ref{monomial}.

If $\Delta(U)Z=0$, the product of $\Delta$ and the final separator belongs to $I_Y$. Its restriction to $C$ is zero. The coordinate ring of $C$ is a domain and the separator has nonzero restriction, so $\Delta$ vanishes identically there.
\end{proof}

\subsection{Projecting the input}
An identity of rows on a coset can be applied directly to inputs satisfying its binomial equations. The inputs producing an isolated output might initially have none of these symmetries.

\begin{lem}\label{project}
Let $b$ be a bounded complex vector array satisfying $F(U)b=0$ and $P(U)b=Z$. Suppose
\eq{U^{u_i}Z=\xi_i Z\qquad(1\leq i\leq s)}
for the data in \eqref{coset}. There is a bounded complex vector $c$ with the same equations $F(U)c=0$, $P(U)c=Z$, and $U^{u_i}c=\xi_i c$ for all $i$.
\end{lem}
\begin{proof}
Take the averages
\eq{b_H=\frac1{H^s}
 \sum_{0\leq k_1,\ldots,k_s<H}
 \left(\prod_i \xi_i^{-k_i}\right)
 U^{\sum_i k_i u_i}b.}
They have norm at most $\|b\|_\infty$. Every term including its phase gives exactly $Z$ after applying $P$, and zero after applying $F$. In $(U^{u_i}-\xi_i)b_H$ all terms except two boundary faces cancel. The norm is at most $2\|b\|_\infty/H$. A diagonal subsequence converges at every coordinate because the index set is countable and closed bounded disks in $\C$ are compact. Finite sums of shifts commute with this pointwise limit. If $s=0$ take $c=b$.
\end{proof}

\begin{thm}\label{point}
Every bounded integer solution of $F(U)a=0$ belongs to $\J^\perp$.
\end{thm}
\begin{proof}
Take $P\in\J$ and assume $Y=P(U)a\ne0$. Integrality and boundedness hold for $Y$ because $P$ has finitely many integer coefficients. Choose $C,S,Z$ by Lemma~\ref{isolate}. Apply Lemma~\ref{project} with $b=S(U)a$. The resulting $c$ is killed componentwise by the ideal of $C$.

Let $r$ be the rank of $F$ over the fraction field of the coordinate ring of $C$. Every augmented minor of size $r+1$ after adjoining $P$ vanishes on the torsion points of $C$, since at such a point the row is in the span and the rank is at most $r$. By density each such minor vanishes on $C$. This is automatic if $r=n$. Choose an $r$-row set $I$ and $r$-column set $D$ with $\Delta=\det F_{I,D}$ nonzero generically on $C$.
Over the fraction field the chosen rows span $P$. Solving on $D$ and clearing the denominator gives on $C$
\eq{\Delta P=P_D\,\operatorname{adj}(F_{I,D})\,F_{I,*}.}
For $r=0$ use $\Delta=1$ and right side zero. Each entry of the discrepancy is in the ideal of $C$. Applying both sides to $c$ therefore gives
\eq{\Delta(U)Z=0,}
since the selected rows kill $c$. This contradicts the second assertion of Lemma~\ref{isolate}.
\end{proof}

The projection is essential to this reasoning. The fact that a discrepancy vanishes on $C$ only entitles us to apply it to an array killed by the ideal of $C$. In particular one cannot simply apply that discrepancy to $a$ after establishing a property of $P(U)a$. The averaging above preserves the actual output at every site, even a value at a site occurring only once in the original configuration.

\subsection{The reverse test}
\begin{prop}\label{reverse}
If $P\notin\J$, some periodic integer solution of the homogeneous system has $(P(U)a)(0)\ne0$.
\end{prop}
\begin{proof}
At a torsion point $z$ witnessing failure choose $v\in\ker F(z)$ with $P(z)v\ne0$ by linear duality. The complex array $t\mapsto z^t v$ is periodic and solves the system. On its finite period cell the system is an integer matrix. Its complex kernel is spanned by rational vectors by elimination. At least one of these has nonzero observation, and clearing denominators gives the claim.
\end{proof}

\section{A finite presentation of the torsion tests}
The pointwise implication was proved without computing the cosets attached to a solution. We next construct different cosets which depend only on the matrix. Their role is to package infinitely many linear tests into a map to a module with a tractable additive basis.

\subsection{A bound on ratios}
We recall the rational coefficient case of Mann's theorem \cite{mann}, giving the proof to specify the enumeration bound. A vanishing sum is irredundant if it is nonempty and no proper nonempty subsum vanishes.

\begin{lem}\label{mann}
Let $c_j$ be nonzero rational numbers and $\alpha_j$ roots of unity. Suppose
\eq{\sum_{j=1}^h c_j\alpha_j=0}
is irredundant. The order of every $\alpha_i/\alpha_j$ divides the product of the primes at most $h$.
\end{lem}
\begin{proof}
Divide all roots by $\alpha_1$ and denote the resulting roots by $\beta_j$. Let $l$ be the least common multiple of their orders. For $p^e$ exactly dividing $l$ choose a primitive $p^e$-th root $\zeta$. Each $\beta_j$ can be written uniquely as $\zeta^{a_j}$ times an $(l/p^e)$-th root, with $0\leq a_j<p^e$. Reduce $a_j$ modulo $p$ by absorbing powers of $\zeta^p$ into the field $K=\Q(\mu_{l/p})$. We obtain
\eq{b_0+b_1\zeta+\cdots+b_{p-1}\zeta^{p-1}=0}
with $b_i\in K$. At least two residue groups occur, since $\beta_1=1$ and some $\beta_j$ has order divisible by $p^e$.

The degree of $K(\zeta)$ over $K$ is $\varphi(l)/\varphi(l/p)$ by the cyclotomic degree formula. For $e>1$ it is $p$, forcing all $b_i$ to vanish. This gives a proper vanishing subsum. For $e=1$ the degree is $p-1$ and the unique relation up to scale has all coefficients equal. They cannot all be zero by the same argument. Every residue group occurs, so $p\leq h$. Thus $l$ is squarefree with all prime factors at most $h$.
\end{proof}

\begin{prop}\label{cover}
Given finitely many rational Laurent polynomials one can list finitely many torsion cosets contained in their common zero set and covering every torsion point of that set.
\end{prop}
\begin{proof}
Discard zero polynomials. For each remaining polynomial partition its terms into nonempty blocks in all possible ways. For a block $D$ choose a base exponent $v_D$. Enumerate all assignments of roots $\eta_v$ of order dividing the product in Lemma~\ref{mann} for $h=|D|$, using $\eta_{v_D}=1$. Retain the assignments satisfying
\eq{\sum_{v\in D}c_v\eta_v=0.}
One can do this by reduction modulo a cyclotomic polynomial. For each simultaneous choice impose $x^{v-v_D}=\eta_v$ and apply Lemma~\ref{monomial}. Every resulting coset is contained in the zero set by summing within blocks.

Conversely at a torsion zero, each polynomial sum may be split into irredundant vanishing subsums by successively removing minimal nonempty vanishing subsums. The ratios in each block are among the enumerated assignments by Lemma~\ref{mann}. This proves coverage. An empty list of equations gives $T$. A nonzero monomial cannot form any retained block.
\end{proof}

The proof avoids a possible problem with selecting only isolated torsion points. Even if the system has no isolated zeros, the rank of a symbol on a positive dimensional component may fall again along a smaller positive dimensional set. The tests must include that smaller set whenever it carries torsion points.

\subsection{Cyclotomic coordinate modules}
Fix coordinates \eqref{coset} for $C$. Let $h$ be the least common multiple of the orders of its fixed coordinates, with $h=1$ for none. Write $\zeta_h$ for a primitive $h$-th root. The substitution
\begin{align*}
 \rho_C:R&\longrightarrow B_C,\\
 B_C&=\Z[\zeta_h][t_1^{\pm1},\ldots,t_{d-s}^{\pm1}],\\
 y_i&\longmapsto
 \begin{cases}\xi_i&i\leq s,\\t_{i-s}&i>s\end{cases}
\end{align*}
makes $B_C$ an $R$-module. The $\xi_i$ generate a group of order $h$ inside the cyclic group of $h$-th roots, so their products and inverses include $\zeta_h$. In particular this substitution is surjective. A Laurent polynomial vanishes identically on $C$ exactly when its substitution is zero. Complexification is unnecessary for computing that equality.

The additive group of $B_C$ has basis
\begin{equation}\label{basis}
 \zeta_h^i t^v,\quad 0\leq i<\varphi(h),\
 v\in\Z^{d-s}.
\end{equation}
The independence follows by comparing Laurent coefficients and using the minimal polynomial of $\zeta_h$. Generation follows by division by that monic polynomial. All computations thus use finite lists of integers even when the additive rank is infinite.

\subsection{The determinant map}
For each $r$ with $0\leq r\leq m$ and $r<n$, apply Proposition~\ref{cover} to the minors of $F$ of size $r+1$. Call the resulting list $\mathcal C_r$. It covers the torsion points where the rank is at most $r$. When $r=m<n$ it is the whole torus as a single coset. For $C\in\mathcal C_r$, choose any $r$ row indices $I$ and $r+1$ column indices $D$. Define
\begin{equation}\label{det}
 \theta_{C,I,D}(P)=
 \rho_C\left(\det\begin{pmatrix}
 F_{I,D}\\ P_D
 \end{pmatrix}\right).
\end{equation}
Use all choices. If $r=0$, this selects just one entry of $P$. Denote their direct sum by
\eq{\theta:R^n\to B=\bigoplus_{r,C,I,D} B_C.}
Copies are kept distinct. The map is $R$-linear by expansion along its last row.

\begin{prop}\label{embed}
The kernel of $\theta$ is $\J$. The module $B$ is finitely generated over $R$ and has an explicit additive basis. Given $P$ one can compute the finitely supported coordinate vector of $\theta(P)$.
\end{prop}
\begin{proof}
For $P\in\J$ every determinant \eqref{det} vanishes at each torsion point of $C$ because the augmented matrix has rank at most $r$. Density gives zero substitution. Conversely let all substitutions vanish and take a torsion point of rank $r<n$. It belongs to some $C\in\mathcal C_r$. All augmented minors of size $r+1$ vanish there, since those that omit $P$ vanish by the rank assumption. Thus $P$ is in the row span. At rank $n$ this holds for every row. Each summand is cyclic over $R$, and the remaining assertions follow from \eqref{basis}.
\end{proof}

\begin{ex}[A rank drop inside a rank drop]
Take two variables and
\eq{F=\begin{pmatrix}x-1&0\\0&y-1\end{pmatrix}.}
The generic rank is two. At $x=1$, $y\ne1$ a valid row $(P_1,P_2)$ must have $P_1=0$, and the other line gives $P_2=0$ there. Continuity forces both conditions at the intersection. Here the test at rank zero happens to be redundant.

Change the matrix to the single row $(x-1,y-1)$. Away from the origin of the translated coordinates the rank is one. The determinant test forces
\eq{(x-1)P_2=(y-1)P_1.}
Coprimality in the Laurent ring forces a common polynomial multiplier of the row. Again both entries vanish at $(1,1)$. But if the row is $(x-1,0)$, the determinant test only forces $P_2=0$. The test at rank zero now supplies the indispensable condition $P_1(1,y)=0$. Keeping every stratum avoids a case-by-case divisibility analysis.
\end{ex}

\section{Periodic quotients and finite separation}
For a positive integer $M$ write
\eq{K_M=(x_1^M-1,\ldots,x_d^M-1)\subset R.}
An additive functional on an $R$-module $E$ will be called $M$-periodic if it kills $K_ME$. Equivalently it takes the same value on $x_i^M e$ and $e$ for every $i,e$. No linearity over $R$ is required. In particular an additive functional on $R^n$ with values in $\Z$ is periodic exactly when the corresponding integer array is periodic.

\begin{lem}\label{quotient}
Let $h_0$ be the least common multiple of the integers $h$ for the summands of $B$, or one for the empty sum. For $h_0\mid M$ the group
\eq{B_M=B/K_MB}
is free abelian of finite rank. Given a finite subset of the additive basis of $B$, for all sufficiently large such $M$ it maps to part of a basis of $B_M$. The required lower bound is computable.
\end{lem}
\begin{proof}
The ideal $K_M$ contains $x^{Mv}-1$ for every $v\in\dd$, by the identities
\begin{align*}
 ab-1&=a(b-1)+(a-1),\\
 a^{-1}-1&=-a^{-1}(a-1).
\end{align*}
It therefore has the same description in any unimodular monomial coordinates, applying the same argument to the inverse change. On $B_C$ the fixed coordinates contribute zero since their orders divide $M$. The remaining quotient is
\eq{\Z[\zeta_h][(\Z/M\Z)^{d-s}],}
the group ring of the finite exponent group. Indeed reducing exponents modulo $M$ defines a surjection to this group ring, and sending a group basis element to any representing monomial gives the inverse on the quotient.

The additive basis now has exactly the form \eqref{basis} with $v$ reduced modulo $M$. Within each summand choose $M$ greater than all absolute coordinate differences of the finitely many selected exponents. Distinct exponents remain distinct. Distinct cyclotomic basis indices also remain distinct. This gives the assertion, including summands with no free variable.
\end{proof}

\subsection{Separating elements of a quotient}
We need a different finiteness property for modules that may have additive torsion. We include details to keep the two uses of finite quotients distinct.

\begin{lem}\label{finitefield}
Every maximal ideal $\mathfrak m$ of $R$ has finite residue field.
\end{lem}
\begin{proof}
The field $k=R/\mathfrak m$ is generated as a ring over $\Z$ by the images of finitely many variables and their inverses. In positive characteristic it is a finitely generated algebra over a finite field, hence a finite extension by Zariski's lemma. In characteristic zero it is likewise a finite extension of $\Q$. For the latter possibility, clear denominators in the monic minimal polynomials of the ring generators by inverting a common integer $b>0$. Every generator is integral over $\Z[1/b]$. Consequently $k$ is integral over that ring. If $p$ is a prime not dividing $b$, a monic relation for $1/p$ multiplied by its leading denominator would give $1\in p\Z[1/b]$, a contradiction.
\end{proof}

\begin{lem}[Finite separation]\label{separate}
Let $E$ be a finitely generated $R$-module. Every finite set of distinct elements maps injectively to a finite $R$-module quotient of $E$.
\end{lem}
\begin{proof}
It suffices to preserve each nonzero difference in some finite quotient and take the image in their finite product. For a nonzero difference $e$ choose a maximal ideal $\mathfrak m$ containing its annihilator. The image of $e$ in $E_{\mathfrak m}$ is nonzero, since no element outside $\mathfrak m$ annihilates $e$.

For clarity, in the Noetherian local ring $S=R_{\mathfrak m}$ put $I=\mathfrak m S$, $H=E_{\mathfrak m}$ and $D=\bigcap_{j\geq0}I^jH$. The graded ring
\eq{\mathcal R=\bigoplus_{j\geq0} I^jT^j}
is Noetherian because it is generated over $S$ by the products of $T$ with a finite generating set of $I$. The graded module with pieces $I^j H T^j$ is finite over $\mathcal R$, generated in degree zero. Its submodule with pieces $(D\cap I^jH)T^j$ has finitely many homogeneous generators. Above their degrees every piece has coefficients in $ID$. But $D\cap I^jH=D$ for each $j$. Thus $D=ID$ and Nakayama's lemma gives $D=0$. Explicitly, a finite generating column of $D$ is fixed by a matrix with entries in $I$. Subtract that matrix from the identity and take the adjugate. Its determinant is a unit killing every generator.

This is the Artin--Rees proof of Krull intersection, cf.\ \cite{am}. It shows $e\notin\mathfrak m^j E$ for some $j$. The successive layers $\mathfrak m^iE/\mathfrak m^{i+1}E$ are finite dimensional over the finite field of Lemma~\ref{finitefield}, so $E/\mathfrak m^j E$ is finite.
\end{proof}

\begin{cor}\label{membership}
Given a finite list of generators for a submodule $A\subset B$ and $b\in B$, one can decide whether $b\in A$.
\end{cor}
\begin{proof}
Enumerate Laurent combinations of the generators, comparing coordinates in $B$. In parallel enumerate finite abelian groups with $d$ commuting automorphisms, and $R$-linear maps from $B$ to these modules killing the generators. A map nonzero on $b$ certifies nonmembership. Lemma~\ref{separate} applied to $B/A$ ensures success of one of the searches.

Here is a finite way to test the maps. For one summand use generators $1,\zeta_h,\ldots,\zeta_h^{\varphi(h)-1}$ over $R$. For each fixed $y_i$ impose its multiplication matrix for $\xi_i$ in this basis. There are no further relations. Indeed these matrices are invertible over $\Z$ and commute. Reduce every word in the fixed variables and their inverses by the matrices. The remaining Laurent combinations in the free coordinates are independent by \eqref{basis}. Test the resulting finite relations on proposed images of the generators. Finite groups and automorphisms may even be enumerated by their operation tables.
\end{proof}

\subsection{Why two kinds of quotient appear}
A finite group quotient detects failure of a proposed membership. Its additive group may have torsion, so a homomorphism from it to $\Z$ is always zero. In contrast $B_M$ retains a large free abelian group even though the variables act with finite order. We will arrange that a map from $B$ to a finite group factors through $B_M$. This will permit lifting values modulo $\Z$ to actual rational values on a basis. Restriction to $A$ will then produce integers.

\section{Integral interpolation on a submodule}
Let $A$ be any $R$-submodule of the module $B$ of Proposition~\ref{embed}. We write $A^*=\operatorname{Hom}_{\Z}(A,\Z)$ and use the same notation for other additive groups. Fix elements $a_1,\ldots,a_k\in A$. Denote by $H$ their additive span. The following two groups have the same rational span but can have different indices over $H$:
\begin{align*}
 D&=B\cap \operatorname{span}_{\Q}H,\\
 S&=A\cap \operatorname{span}_{\Q}H.
\end{align*}
The intersections are in $B\otimes_{\Z}\Q$, into which $B$ embeds by freeness. In particular $S=A\cap D$. The group $D$ is the saturation of $H$ inside $B$, while $S$ saturates only through elements of $A$.

\begin{lem}\label{sat}
Both $S$ and $D$ are finitely generated free abelian groups, and $D/H$ is finite. For all sufficiently large $M$ divisible by $h_0$, the map $D\to B_M$ is injective with image a direct summand.
\end{lem}
\begin{proof}
All $a_i$ are supported in a common finite part of the basis \eqref{basis} across the summands. Let $B_0$ be the span of those basis elements. Then $D\subset B_0$ since rational combinations cannot introduce new coordinates. Smith reduction in $B_0$ gives a basis $d_1,\ldots,d_q$ and positive integers $c_1,\ldots,c_r$ such that
\eq{H=\bigoplus_{i=1}^r\Z c_i d_i,\qquad
D=\bigoplus_{i=1}^r\Z d_i.}
Thus $D/H$ is finite, and the subgroup $S$ is free of rank $r$ because $H\subseteq S\subseteq D$. By Lemma~\ref{quotient}, $B_0$ embeds as a direct summand of $B_M$ for the stated $M$. A direct summand of a direct summand is a direct summand.
\end{proof}

\begin{thm}[Integral interpolation]\label{interp}
There is a positive integer $M$ depending only on $A\subset B$ and $a_1,\ldots,a_k$ for which restriction
\eq{\{\lambda\in A^*:\lambda(K_M A)=0\}
 \longrightarrow S^*}
is surjective. One may require in addition that every functional used in this surjection come from a rational functional on $B_M$ taking integer values on the image of $A$.
\end{thm}
\begin{proof}
The finite group $D/S$ embeds into $B/A$ by the definition of $S$. By Lemma~\ref{separate} there is a finite $R$-module quotient $Q$ of $B/A$ on which this finite subgroup injects. Let $\pi:B\to Q$ be the composite. Then
\begin{equation}\label{ker}
 \pi(A)=0,\qquad \ker(\pi|_D)=S.
\end{equation}
Each $x_i$ induces an automorphism of the finite group $Q$ and hence has finite order there. Choose $M$ a common multiple of these orders and $h_0$, large enough for Lemma~\ref{sat}. Then $K_MB\subseteq\ker\pi$ and $\pi$ factors as
\eq{B\xrightarrow{\rho}B_M\xrightarrow{\pi_M}Q.}
All these choices precede the specification of any functional.

Given $\psi\in S^*$, extend it uniquely by rational linearity to a map $\psi_{\Q}:D\to\Q$. Concretely for $d\in D$ choose $l>0$ with $ld\in S$ and divide $\psi(ld)$ by $l$. Independence follows by passing to a common multiple. By \eqref{ker} the formula
\eq{\chi(\pi(d))=\psi_{\Q}(d)+\Z}
defines a character on $\pi(D)$ with values in $\Q/\Z$. It extends to an additive character $\widetilde\chi$ on $Q$. Indeed if a new generator $u$ has order $l$ modulo the current subgroup, choose a value for $u$ whose $l$-fold multiple equals the assigned value of $lu$. Divisibility of $\Q/\Z$ permits that choice. The single relation modulo the subgroup makes the extension well-defined. Iterate through the finite group.

Identify $D$ with $\rho(D)$ and extend a basis of this summand to a basis of $B_M$. On the first part assign the exact rational values $\psi_{\Q}$. On each remaining basis element choose any rational representative of $\widetilde\chi\pi_M$. These assignments give an additive $\Lambda:B_M\to\Q$ satisfying
\begin{align*}
 \Lambda\rho|_D&=\psi_{\Q},\\
 \Lambda\rho\bmod\Z&=\widetilde\chi\pi.
\end{align*}
The second identity holds on the first basis elements by construction of $\chi$. Since $\pi(A)=0$, the restriction $\lambda=\Lambda\rho|_A$ is integer valued. It kills $K_M A$, and its restriction to $S$ is exactly $\psi$.
\end{proof}

The use of $D$ in the basis extension is important. A basis of $S$ need not be part of a basis of $B_M$. Starting with such a basis and assigning arbitrary integer values on it could be impossible. Conversely, using only integer values on $D$ would impose extra divisibility conditions. The quotient $D/S$ measures precisely what must be supplied by fractions.

\subsection{An example with a nontrivial finite quotient}
Take $B=\Z[x^{\pm1}]$, $A=(p,x-1)$ with $p$ a prime, and observe $a_1=p$. Then $H=S=p\Z$ and $D=\Z$ inside the constants. Indeed reduction modulo $p$ followed by evaluation at one kills both generators and detects all constants outside $p\Z$. Here $D/S$ is cyclic of order $p$. An integer functional on $B$ cannot take value one on $p$. The rational functional
\eq{b\longmapsto b(1)/p}
does take that value and is integral on $A$. It factors through $B_1$. This is a scalar instance in which the character correction is indispensable even when the final period is one.

For a variation take $A=(p,x-c)$ with $c$ a nonzero residue modulo $p$, represented by an integer. Then $B/A$ is $\mathbb F_p$ with $x$ acting as multiplication by $c$. Again $S=p\Z$. Let $l$ be the multiplicative order of $c$ modulo $p$. For $l\mid M$ the functional on the cyclic basis $1,x,\ldots,x^{M-1}$ assigning $c^i/p$ to $x^i$ gives an integral restriction to $A$ taking value one on $p$. To see why the period can matter, if $\lambda$ is any periodic integral functional on $A$ put
\eq{u_i=\lambda(px^i),\qquad v_i=\lambda((x-c)x^i).}
The relation $u_{i+1}-cu_i=pv_i$ implies $u_M\equiv c^M u_0\bmod p$. For $u_0=1$ the period must be divisible by $l$. Thus even when the ambient basis has no cyclotomic constants the finite quotient can impose an additional period.

\section{Computing the observation lattice}
We now give two ways of using the preceding theorem. The first computes a period by preserving a finite subgroup. The second avoids constructing the separating quotient explicitly once the target lattice is known. Neither requires a numerical bound for the values of a hypothetical solution.

\subsection{Saturation by a finite search}
Assume that $A$ is given by generators and the $a_i$ by basis coordinates in $B$. Form $B_0$, $H$, and $D$ as in Lemma~\ref{sat}, keeping the matrices of the Smith transformations. Every element of $D/H$ then has a unique representative
\eq{\sum_{i=1}^r v_i d_i,\qquad 0\leq v_i<c_i.}
For each representative decide membership in $A$ by Corollary~\ref{membership}. This does not depend on the representative because $H\subseteq A$. The representatives testing positive together with the generators of $H$ generate $S$. Further integer reduction gives a basis $s_1,\ldots,s_r$ of $S$. In the case $r=0$ all these groups are zero and the only observation vector is zero.

Let $T_0$ be the $r$ by $k$ integer matrix whose $i$-th column consists of the coordinates of $a_i$ in the basis of $S$. Define
\begin{equation}\label{lattice}
 L_{\rm obs}=T_0^{\mathsf t}\Z^r\subseteq\Z^k.
\end{equation}
This formula computes a basis as well as a generating set. Indeed the columns of $T_0$ span $\Q^r$, so its transpose has trivial kernel. A vector $w$ lies in this subgroup if and only if the prescription $a_i\mapsto w_i$ extends to an integer functional on $S$.

\begin{prop}\label{compute}
The subgroup \eqref{lattice} is the set of values of all additive integer functionals on $A$ at $a_1,\ldots,a_k$. Every vector in the subgroup is attained by a periodic functional of one computable common period.
\end{prop}
\begin{proof}
Every functional restricts to $S$, giving the upper inclusion. For the lower inclusion use Theorem~\ref{interp}. To find the finite quotient in its proof, for each representative of $D/H$ testing negative retain one witnessing finite map from Corollary~\ref{membership}. Combine these maps by taking their product. The kernel on $D$ is exactly $S$, and all generators of $A$ are killed. The image is a suitable $Q$. Compute the action orders by enumeration in the finite group and use the explicit size bound from Lemma~\ref{quotient}. The extension of characters in Theorem~\ref{interp} requires only solving integer multiples in $\Q/\Z$, which is done by dividing representatives.
\end{proof}

\subsection{Finite certificates of failure}
An unattainable vector $w$ fails in one of two ways. If it is outside the rational image of $T_0^{\mathsf t}$, a vector $u\in\Z^k$ gives
\eq{\sum_i u_i a_i=0,\qquad \sum_i u_i w_i\ne0.}
If it is in the rational image there is a unique rational functional $\psi$ on $D$ with the required values, since the $a_i$ span $D$ rationally. Failure means $\psi(s)\notin\Z$ for some $s\in S$. Choose $l>0$ and integers $u_i$ with
\eq{ls=\sum_i u_i a_i.}
Then $l$ does not divide $\sum_i u_iw_i$. Conversely either witness proves failure immediately. In the second case $s\in A$ can be certified by giving a Laurent combination of the known generators. Verifying either kind of obstruction thus needs no check of infinitely many group elements.

\subsection{Index and prime divisors}
The saturation of $L_{\rm obs}$ in $\Z^k$ consists of the integer vectors in its rational span. Its quotient by $L_{\rm obs}$ has the same elementary divisors as $S/H$. Indeed the nonzero Smith factors of $T_0$ describe $S/H$, and transposition preserves the nonzero Smith factors. This gives the formula
\eq{[\sat(L_{\rm obs}):L_{\rm obs}]=[S:H].}
In particular it divides $[D:H]$, a quantity known before the membership tests. A prime that does not divide $[D:H]$ can never obstruct the integrality of a rationally consistent integer observation vector. This conclusion concerns the observation index. As the example of $(p,x-c)$ shows, the output period has different arithmetic.

\begin{cor}\label{prime}
Let $w$ be rationally consistent. The least positive integer $b$ for which $bw$ is attainable is the least common multiple of the reduced denominators of $\psi(s_j)$ over a basis of $S$. It divides the exponent of $D/H$.
\end{cor}
\begin{proof}
The restriction of $b\psi$ to $S$ is integral exactly under the stated divisibility conditions. The exponent of $D/H$ sends every $s_j$ into $H$, where $\psi$ is already integral.
\end{proof}

\section{From modules to homogeneous systems}
Return to the matrix $F$ and set $A=\theta(R^n)$ with $\theta$ from \eqref{det}. This choice has an explicit generating list $\theta(e_1),\ldots,\theta(e_n)$ for the standard rows. An arbitrary function $a:\dd\to\Z^n$ corresponds bijectively to an additive functional on $R^n$ by
\begin{equation}\label{pair}
 \ell_a(x^v e_j)=a_j(v).
\end{equation}
The monomial rows form an additive basis. In particular
\eq{\ell_a(x^v P)=(P(U)a)(v).}
The functional factors through $\theta$ exactly when $a\in\J^\perp$. Indeed killing $\J$ at zero already gives the same identity everywhere by closure of $\J$ under monomial multiplication. Every such $a$ solves the homogeneous system since the rows of $F$ belong to $\J$.

\begin{thm}[Simultaneous observations]\label{observations}
Fix rows $P_1,\ldots,P_k$ and consider the observation vector
\eq{\mathcal O(a)=\big((P_i(U)a)(0)\big)_{i=1}^k.}
The following three images under $\mathcal O$ coincide:
\begin{enumerate}
\item integer arrays in $\J^\perp$,
\item bounded integer solutions of $F(U)a=0$,
\item $M$-periodic integer solutions of $F(U)a=0$, for a computable common $M$.
\end{enumerate}
They equal \eqref{lattice} with $a_i=\theta(P_i)$.
\end{thm}
\begin{proof}
The third class is contained in the second, and the second in the first by Theorem~\ref{point}. The image of the first is the image of $A^*$ on the specified elements by \eqref{pair}. Proposition~\ref{compute} realizes each such tuple by a functional on $A$ killing $K_M A$. Its composite with $\theta$ gives an $M$-periodic array by \eqref{pair}, and every translate of every row of $F$ has zero image under $\theta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{closure}]
Take monomial rows for each window. Theorem~\ref{observations} gives a periodic point in every basic neighborhood of each point of $\J^\perp$. The latter set is closed because every defining equation uses finitely many coordinates. The inclusions from Theorem~\ref{point} prove both closure equalities. The row assertion follows from that theorem and Proposition~\ref{reverse}, and decidability from Proposition~\ref{embed}.
\end{proof}

\subsection{A second period algorithm}
For a proposed period $b$ form the finite matrix $F_b$ on $(\Z/b\Z)^d$ by summing coefficients with the same residues. Apply the observation rows on the same cell. A Smith computation gives an integer basis of $\ker F_b$, and applying the observations to it gives a generating set for the subgroup $L_b$. An independent check that a proposed period works is the equality
\eq{L_b=L_{\rm obs}.}
One may check only that every basis element on the right belongs to the left. The other inclusion is automatic. Enumerating $b=1,2,\ldots$ stops by Theorem~\ref{observations} and gives the numerically smallest universal scalar period. If a period divisible by $N$ is desired, enumerate only multiples of $N$. A multiple of a working period always works.

It is useful that enumeration can also replace the membership algorithm entirely. Enumerate all relations $\sum u_i a_i=0$ and all pairs
\eq{\sum u_i a_i=l\theta(P),\qquad l>0,\quad P\in R^n.}
At step $j$ impose the first $j$ stages of the enumeration as equalities or congruences on $w$. Call the resulting subgroup $V_j$. Compute the lower subgroup $L_{j!}$ in parallel. The finite certificates above give $\bigcap V_j=L_{\rm obs}$. To conclude termination, an intersection alone would not suffice. The rational relations have a finite spanning set, so eventually $V_j$ lies in the saturation of $L_{\rm obs}$. Inside that group the index of $L_{\rm obs}$ is finite. Hence the upper sequence stabilizes at $L_{\rm obs}$. A working period divides $j!$ eventually, proving that equality of the two computed subgroups occurs in finite time.

\section{Periodic data and linear extensions}
\subsection{Making the target an unknown}
We give the reduction with periodic coefficients from the outset. For a fixed finite set $E$ of offsets let the equations be
\begin{equation}\label{periodic}
 \sum_{j=1}^n\sum_{u\in E} f_{ij}(v,u)a_j(v-u)=g_i(v)
\end{equation}
where the coefficients in $v$ and the targets have period $N$. Use the representatives $R_N=\{0,\ldots,N-1\}^d$. Write
\eq{v=Nt+r,\qquad r-u=Nq(r,u)+s(r,u)}
with $r,s(r,u)\in R_N$. Negative offsets are allowed and the division is componentwise with nonnegative remainders. Set
\eq{b_{j,r}(t)=a_j(Nt+r).}
Introduce a variable $c_{i,r}$ on the same lattice for each target entry. The equations become
\begin{align*}
 \sum_{j=1}^n\sum_{u\in E} f_{ij}(r,u)
 b_{j,s(r,u)}(t+q(r,u))&=c_{i,r}(t),\\
 c_{i,r}(t+e_l)-c_{i,r}(t)&=0
\end{align*}
for all $i,r,t$ and coordinate directions $l$. Here $e_l$ is the lattice unit vector. The second row forces constancy because one can move between any two sites by unit steps in either direction. All equations now have constant integer coefficients and zero right side after moving $c$ to the left.

The observations are all $c_{i,r}(0)$ and, for each $(j,v)\in W$, the entry $b_{j,r}(t)$ for its decomposition. They depend on the prescribed positions and the input period alone. Every bounded original solution gives a bounded solution of this homogeneous system. Conversely the constants specify the target and the residue arrays assemble uniquely to give an original solution. Boundedness is preserved in both directions because only finitely many residues occur. If the coarse period is $b$ then the original period is $Nb$.

\begin{proof}[Proof of Theorem~\ref{main}]
Apply Theorem~\ref{observations} to the new system. This gives the subgroup $L$ and period $M=Nb$. On the $M$-cell solve the equations for each basis vector of $L$ with all marked values imposed. These are finite systems of integer equations and have solutions by the theorem just applied. Keep one solution per basis vector.

Let $V$ be the matrix of basis columns of $L$ in the ambient data lattice and $U_0$ the matrix of the corresponding solutions on the output cell. The formula $Vz\mapsto U_0z$ is well-defined and additive because the columns of $V$ are independent. If the rank is positive choose a rational left inverse $D_0$ of $V$ by inverting a nonsingular maximal square submatrix on selected rows. Then
\eq{\|U_0z\|_\infty\leq
 \|U_0D_0\|_{\infty\to\infty}\|Vz\|_\infty.}
The largest absolute row sum of $U_0D_0$ is computable. Take its ceiling for $C$. In rank zero choose the zero solution and $C=0$. The same proof establishes all three conclusions for \eqref{periodic}.
\end{proof}

\subsection{Fibres and local conditions}
For a fixed target $g$, project $L$ to the target coordinates. If $g$ is in that image, integer reduction gives a single $w_0$ with $(g,w_0)\in L$. The set of windows is then
\eq{w_0+\{w:(0,w)\in L\}.}
Thus the fibre over a target is empty or a computable affine lattice. The period remains uniform over the whole fibre.

\begin{cor}\label{pres}
One can decide the existence of a bounded signed integer solution subject to any prescribed Presburger condition on finitely many observations and the target entries. When a solution exists one can find a periodic witness.
\end{cor}
\begin{proof}
Include every required site in the window. Form the formula asserting the existence of an integer coefficient vector $z$ such that the given condition holds on $Vz$. Linear combinations of sites, translates, and prescribed values of the target are represented by integer linear terms or equalities. This is a sentence of Presburger arithmetic and is decidable \cite{pres}. In the affirmative case enumerate $z$ by increasing maximum absolute value, testing the formula for each candidate. Use the extension matrix on a successful vector.
\end{proof}

Quantifiers in this result range over integers in the formula. Positions used by the observations are fixed before the formula is applied. Allowing an integer quantifier to select an arbitrary site of an unknown array would change the problem.

\section{Changes of coefficients and of group}
\subsection{Congruences at every site}
The finite restrictions of Corollary~\ref{pres} can be supplemented by certain infinite families of restrictions. Let $D$ be another periodic matrix of finite difference operators, $b$ a periodic integer target and $q_i$ positive integers. Impose
\eq{(Da)_i(v)\equiv b_i(v)\pmod{q_i}\qquad(v\in\dd).}
Introduce one extra integer array $u_i$ per congruence and the equation
\eq{(Da)_i(v)-q_i u_i(v)=b_i(v).}
Every solution respecting the congruences determines a unique $u_i$. If $\|a\|_\infty\leq H$ then
\eq{\|u_i\|_\infty\leq
 \frac{C_i H+\|b_i\|_\infty}{q_i}}
where $C_i$ is the largest sum of the absolute coefficients in row $i$ over one period cell. Thus the augmented problem preserves bounded solvability. Forgetting the auxiliary arrays preserves periodicity. Apply the periodic coefficient theorem using the least common multiple of all input periods.

In particular one can constrain the residue of every unknown at every site modulo a fixed integer, with different prescribed residues in different parts of the period cell. This use of a finite alphabet of residues is compatible with the additive structure. A permitted residue may still be represented by arbitrarily large integers of either sign.

\subsection{Finitely generated abelian groups}
\begin{thm}\label{abelian}
Let $G$ be a finitely generated abelian group given by a finite abelian presentation. On $G$ take a finite system of integer convolution equations with coefficients and targets periodic under a given finite-index subgroup $H$. For any finite window one can compute the joint target and window lattice, a finite-index subgroup of $H$ serving as common period group, and a linear extension with a computable norm bound.
\end{thm}
\begin{proof}
Write $G=\Z^d/L_0$ with a finite generating list $l_1,\ldots,l_b$ for $L_0$. Let $\pi$ be the quotient. Choose a lift of each offset and marked position. Pull back coefficients and targets, and impose on every lifted unknown the equations
\eq{(U^{l_i}-1)a_j=0\qquad(1\leq i\leq b).}
These imply invariance under all of $L_0$ by composition and inversion. Thus the arrays descend uniquely and the choice of lifts is immaterial. The norms before and after descent are identical.

The preimage of $H$ contains $N\dd$ for some computable $N$, for instance the exponent of $G/H$ computed by Smith reduction. Pullback on finite target cells is an integral linear injection. Compute the inverse image of the lattice in Theorem~\ref{main} under that injection and the identity on marked values, using integer elimination. The common period descends to $\pi(M\dd)$, contained in $H$ and of finite index. The extension map descends on this inverse image. If $G$ is presented with no generators one can use one generator with the relation making it zero.
\end{proof}

\subsection{Values in a finitely generated abelian group}
There is also a distinction between the group of sites and the group of values. Let each unknown have values in a given finitely generated abelian group and let each coefficient be a homomorphism to the value group of its equation. Call an array bounded if its range is finite. In free coordinates this is precisely ordinary boundedness.

\begin{cor}
With the same periodic input convention, every finite restriction of a bounded solution with such values occurs in a periodic solution. A common period is computable. The attainable joint data form a computable subgroup of the finite product of the specified value groups.
\end{cor}
\begin{proof}
Choose generators and diagonal presentations for all value groups. Represent a free coordinate by its integer value and a cyclic coordinate by a chosen integer representative. A homomorphism has an integer matrix of lifts on generators, since the images of those generators are given. Changing a representative leaves the output class unchanged because the maps respect the relations.

Lift every free output equation to equality of integers and every finite cyclic output equation to a congruence. A bounded solution can be lifted with bounded representatives by choosing least nonnegative residues. Conversely projecting any bounded solution of these lifted conditions returns a bounded solution. Include the lifted target and marked coordinates as data, and project the resulting subgroup to the original finite product of groups. Its image is generated by the projections of the computed generators. Every projected pair has a lift in the lattice and hence a periodic solution with the same uniform period.
\end{proof}

An additive choice of extensions on a quotient requires extra care. Already for one site the map $\Z/4\Z\to\Z/2\Z$ has no additive section, since every element mapping to one has order four. This explains why the last corollary omits the linear choice assertion of the free case.

\subsection{Orders and archimedean bounds}
Let $\mathcal O$ be an order in a number field $K$, with a specified integral basis as a free $\Z$-module and given multiplication table. Consider equations over $\mathcal O$ and require a uniform bound for the absolute values of the solutions under every embedding $K\hookrightarrow\C$.

\begin{cor}\label{orders}
With this boundedness convention the conclusions of Theorem~\ref{main} hold for $\mathcal O$-valued solutions, with an additive choice of extensions and a $\Z$-basis of attainable data.
\end{cor}
\begin{proof}
Write each unknown in the given basis. Multiplication by a coefficient is an integer matrix. The simultaneous embedding map, taking one embedding per real place and real and imaginary parts at one embedding per complex pair, is an invertible real linear map on the coordinate space. Indeed the matrix of all embeddings has nonzero determinant by separability, and passing from conjugate rows to real and imaginary parts is invertible over $\C$. Bounds in either norm imply bounds in the other by the two matrix norms. Computable upper bounds for them follow by approximating the algebraic entries with certified rational intervals until the lower bound for the absolute determinant is positive. Apply the integer theorem to the expanded system.
\end{proof}

One real embedding alone can send infinitely many algebraic integers into a bounded interval. For example the elements $n\sqrt2-\lfloor n\sqrt2\rfloor$ of $\Z[\sqrt2]$ lie in $[0,1)$ and are distinct. Their conjugates are unbounded. The finite range argument therefore uses genuinely simultaneous bounds.

\section{A criterion using a rational particular solution}\label{alt}
We give a second proof of periodic existence and effective uniformity for an empty window in the constant coefficient problem. It gives a useful obstruction in the original $n$ columns, without adding variables for the target. It also exhibits exactly where an invariant probability measure suffices. A measure obtained from averages may ignore a prescribed finite patch, so this argument alone would not prove Theorem~\ref{observations}.

\begin{thm}\label{character}
Suppose $g$ has period $N$. First solve the $N$-cell equations over $\Q$. Failure implies that no bounded integer solution exists. Given any rational solution $b$ on the cell, form the character
\eq{\chi_b(x^v e_j)=-b_j(v)+\Z\in\Q/\Z.}
There is a bounded integer solution if and only if $\chi_b$ vanishes on $\J$. If so there is a periodic integer solution.
\end{thm}

The criterion is independent of the particular solution. Indeed the difference of two choices is rational, homogeneous and periodic. Clearing denominators and applying Theorem~\ref{point} shows that its evaluation on $\J$ is zero even before reduction modulo one. In the following proof one can alternatively expand the difference in finite Fourier characters and use \eqref{jdef} at their frequencies.

\subsection{Spectral support of a scalar output}
We give the spectral argument independently of the pointwise projection. The joint spectral measure below is the positive scalar measure obtained by applying the projection-valued measure of the commuting shifts to the indicated vector on both sides. Its support is closed in the unit torus.

Let $Y$ be a bounded integer-valued random variable on a probability space with commuting measure-preserving invertible shifts $U_1,\ldots,U_d$. Write $\Sigma$ for the support of its joint spectral measure on the unit torus. Then the complex Zariski closure of $\Sigma$ in the torus is a finite union of torsion cosets.

Here are details that account for the field of definition. For any complex Laurent polynomial $P$, the condition $P(U)Y=0$ is equivalent to vanishing on $\Sigma$ by the spectral theorem for commuting unitaries \cite{rudin}. On any given finite set of exponents this is a finite linear system with integer coefficients, by listing the finitely many joint values of the translates of $Y$ having positive probability. Its complex solution space is spanned by integral solutions. Thus the vanishing ideal is generated by integral Laurent polynomials, and by Noetherianity finitely many suffice.

For these generators $L$ take $q$ divisible by all primes at most $\max_L\|L\|_1\|Y\|_\infty$, using $q=1$ when no conditions occur. The dilation argument gives

$$
L(U^{1+kq})Y=0\qquad(k\ge0).
$$

Indeed, if $L(U^u)Y=0$ and $p$ is larger than the bound, the congruence $L(U^{up})\equiv L(U^u)^p$ modulo $p$ forces $L(U^{up})Y$ to have values divisible by $p$ and strictly smaller in absolute value. Iterate over prime factors of $1+kq$.

At each $\alpha\in\Sigma$ group the terms $c_w x^w$ of each $L$ by equal values of $\alpha^{qw}$. The equations for consecutive $k$ give a Vandermonde system, so the sums of $c_w\alpha^w$ vanish separately in each group. Fixing the ratios of monomials within those groups to their values at $\alpha$ gives only monomial equations with $q$-th roots of unity. Their solution set contains $\alpha$, is a finite union of torsion cosets by Smith normal form, and satisfies every generator. Only finitely many groupings and ratios are possible. This proves the scalar fact, including empty support.

\subsection{The moving row space}

Suppose $a$ is a bounded integer solution. Averaging over translates by $N\mathbb Z^d$ in growing boxes and taking a pointwise convergent subsequence gives a real periodic solution by the vanishing boundary ratio. Hence there is a rational $N$-periodic solution $b$ by linear algebra. Take any such solution and clear denominators by $D>0$. Set $h=D(a-b)$, a bounded integer vector solving the homogeneous system.

Take the compact shift orbit closure of $h$ in the product of its finite alphabet. Give it a shift-invariant probability measure by taking a weak subsequential limit of empirical measures over boxes. Write $H_j(z)=z_j(0)$ with shifts chosen so $U^vH_j(z)=z_j(v)$. Thus $F(U)H=0$. Here the variable $z$ denotes an array in the orbit closure, distinct from the torus variables in the functional calculus.

\textbf{Claim.} For every $P\in \J$, $Y=P(U)H$ vanishes almost surely.

Suppose otherwise. The spectral support of $Y$ is nonempty, and its Zariski closure is a finite union of torsion cosets by the scalar spectral argument above, since $Y$ itself is bounded and integral. Choose a maximal coset $C$ among those components, and let $r$ be the generic rank of $F$ on it. Then $P$ belongs to the row space of $F$ over the function field of $C$. Indeed all augmented minors of size $r+1$ vanish on the dense torsion points of $C$. Choose a nonzero $r$-minor $\Delta$ there, taking $\Delta=1$ for rank zero. Clearing denominators by that minor gives a Laurent row $L$ with

$$
\Delta P=LF\quad\text{on }C
$$

by the adjugate formula. This identity is needed only on $C$.

Let $E$ be the joint spectral projection for $C$ intersected with the unit torus. Functional calculus gives

$$
E\Delta(U)Y=E L(U)F(U)H=0.
$$

Thus on $C$ the spectral measure of $Y$ is carried by $\Delta=0$. Its support is consequently contained in the union of the other components and the proper closed subset $C\cap V(\Delta)$. This contradicts the Zariski closure since $C$ is irreducible and not contained in any other component. The claim follows.

Define the additive character $\chi_b:R^n\to\mathbb Q/\mathbb Z$ by

$$
\chi_b(x^v e_j)=-b_j(v)\pmod{\mathbb Z}.
$$

Choose a configuration where the claim holds for all $P\in \J$ at once, using countability. Every configuration in the closure satisfies $z_j(v)/D\equiv-b_j(v+u)$ modulo one for some single shift $u$ modulo $N$, since the alternatives form a finite union of closed sets. Dividing the identities by $D$ and reducing modulo one gives $\chi_b(x^u\J)=0$. Therefore $\chi_b(\J)=0$.

\subsection{An integral periodic lift}

Conversely suppose $b$ exists and $\chi_b(\J)=0$. The character descends to $A=\theta(R^n)\subseteq B$ and kills $IA$ for $I=(D,x_1^N-1,\ldots,x_d^N-1)$.

By Artin--Rees, $A\cap I^l B\subseteq IA$ for some $l\ge1$. Indeed the graded submodule with pieces $(A\cap I^u B)T^u$ of the finite module $\bigoplus I^u B T^u$ over the Noetherian ring $\bigoplus I^u T^u$ has finitely many homogeneous generators. Take $l$ above their degrees.

Thus $\chi_b$ is defined on the image of $A$ in $B/I^l B$. This quotient is finite since $R/I$ is finite and the successive layers are finite modules over it. Extend the character additively to that quotient using divisibility of $\mathbb Q/\mathbb Z$. Take $M$ divisible by $N$, the orders of the actions of all $x_i$ on this finite quotient, and the orders of the fixed roots of unity in Section~5.

The extended character pulls back to

$$
B\Big/\sum_i (x_i^M-1) B.
$$

This is free abelian of finite rank. The ideal of $M$-th power differences is unchanged under unimodular changes of monomial coordinates by the product and inverse identities. Thus on each summand only $t_j^M=1$ remains, giving a finite group ring over $\mathbb Z[\zeta_i]$, itself free abelian. Lift the character on an additive basis to rationals. Pulling back gives a rational additive functional $\Lambda$ on $B$. Now

$$
a'_j(v)=b_j(v)+\Lambda(\theta(x^v e_j))
$$

is integral and $M$-periodic. The correction solves the homogeneous system since every row of $F$ and its translates lie in $\J$. This proves sufficiency.

\subsection{Computing a uniform period}

Let $G$ be the lattice of integral $N$-periodic targets in the rational image of the $N$-periodic system. Compute a rational linear section $g\mapsto b(g)$ on that image. A single denominator $D$ works on $G$ by taking a lattice basis. Each test $P\in \J$ imposes a linear congruence $\chi_{b(g)}(P)=0$ on $G$, killing $DG$. Enumerate all tests by enumerating integral rows and checking $\theta(P)=0$ in the explicitly given cyclotomic Laurent rings.

At stage $s$ compute an upper lattice by imposing the tests found among the first $s$ rows, and a lower lattice by requiring an integer solution of period $N s!$. Both are computable by Smith normal form, in the latter case using the linear map inflating targets to that period. The descending upper lattices stabilize because $G/DG$ is finite. Their intersection equals the union of the ascending lower lattices by the two preceding arguments. A basis of the intersection is finite, so eventually the lattices coincide. Stop at the first equality. This gives the asserted uniform period and the full lattice of solvable targets.

The theorem also holds on a finitely presented abelian group by lifting to a free abelian presentation and adjoining equations imposing invariance of each unknown under each generator of the relation subgroup. Finite-index periods pull back and project to finite-index periods. $\square$

\section{When can the window be omitted from the period bound?}
Theorem~\ref{main} chooses its period after receiving the window. In some systems the dependence on the window can be removed. In others the least common period necessarily tends to infinity along growing boxes, even when each prescribed patch comes from some periodic array. The distinction can be read off from the same cosets used in the interpolation algorithm.

\subsection{Dimension on a period cell}
Let $d_F(b)$ be the rank over $\Z$ of the group of homogeneous integer solutions on the $b$-cell. For $0\le r<n$ put
\eq{V_r=\{z\in T:\rk F(z)\le r\}.}
If $r>m$ take $V_r=T$. Denote by $\mu_b$ the group of $b$-th roots of unity.

\begin{prop}\label{dimension}
For every $b>0$,
\begin{align*}
 d_F(b)&=\sum_{z\in\mu_b^d}(n-\rk F(z))\\
 &=\sum_{r=0}^{n-1}|V_r\cap\mu_b^d|.
\end{align*}
There is an effective finite list of integers $c_{h,j}$ such that
\eq{d_F(b)=\sum_{h,j} c_{h,j}\,{\bf1}_{h\mid b}\, b^j.}
In particular this rank is a quasipolynomial of $b$.
\end{prop}
\begin{proof}
The integer matrix on the cell has the same rational and complex rank, and its integer kernel spans its rational kernel after clearing denominators. The characters $v\mapsto z^v$ of the cell give a basis over $\C$, by the geometric sum identity in each coordinate. On the $n$-dimensional input space for a character the matrix acts by $F(z)$. This proves the first equality. For a rank $k$ symbol there are $n-k$ integers $r$ in the indicated range with $r\ge k$, proving the second.

For each $r$ compute the coset cover of Proposition~\ref{cover}. Intersecting any nonempty sublist amounts to combining the monomial equations defining its members. Smith reduction gives a disjoint union of cosets for that intersection, since distinct choices of roots in a fixed coordinate system are disjoint. For a coset of dimension $j$ and fixed-coordinate order $h$, there are exactly $b^j$ points of $\mu_b^d$ on it if $h\mid b$, and none otherwise. Indeed a unimodular coordinate change permutes $\mu_b^d$. Apply inclusion-exclusion and add the contributions over $r$. On each residue class modulo the least common multiple of the listed $h$ the coefficients are constant.
\end{proof}

The formula counts the rank of the integer group, not the index of its image on a smaller observation space. For example the congruence $u_{i+1}-cu_i=pv_i$ from the earlier coupled system leaves $b$ rational degrees of freedom on a $b$-cell because the $v_i$ are uniquely determined by the $u_i$. Yet attaining $u_0=1$ can depend on $b$ modulo the order of $c$. A dimension formula alone would miss this restriction.

\subsection{A computable dichotomy}
Put $\Omega=V_{n-1}\cap\mu_\infty^d$, the set of torsion points where the symbol has a nontrivial nullspace. Write $W_R$ for all coordinates of all unknowns in $[-R,R]^d\cap\dd$.

\begin{thm}\label{dichotomy}
The following assertions are equivalent for a homogeneous system.
\begin{enumerate}
\item The set $\Omega$ is finite.
\item All bounded integer solutions share one period.
\item Some positive integer $B$ has the property that for each $R$ every attainable patch on $W_R$ can be realized with some period at most $B$.
\item The numbers $d_F(b)$ are bounded.
\end{enumerate}
One can decide these conditions and in the finite case compute the least common period. In the infinite case the least uniform period for $W_R$ tends to infinity.
\end{thm}
\begin{proof}
If $\Omega$ is finite let $M$ be the least common multiple of the orders of its points, using one for the empty set. The rows $(x_i^M-1)e_j$ belong to $\J$ for every direction and component. They vanish at points of $\Omega$ and elsewhere on the torsion subgroup the row span is full. Theorem~\ref{point} gives the second assertion. Conversely if $M$ is a common period, Proposition~\ref{reverse} places all those rows in $\J$. At any $z\in\Omega$, a nonzero $z_i^M-1$ would force every $e_j$ into a proper row space. Hence every order divides $M$. This also proves minimality.

The second condition implies the third. Under the third, take $M=B!$. Every bounded solution agrees on every box with an $M$-periodic solution, so any two sites differing by $Me_i$ have equal values by considering a box containing both. This proves the second condition.

By Proposition~\ref{dimension}, finiteness implies $d_F(b)\le n|\Omega|$. If $\Omega$ is infinite, any finite subset lies on a common cell of frequencies by taking the least common multiple of its orders. Its cardinality bounds the dimension on that cell from below. Finiteness is decidable since a positive dimensional coset in the computed cover has infinitely many torsion points, and zero dimensional cosets are singletons. Finally the least uniform period is nondecreasing with the window by restriction, and a bounded sequence of such periods would give the third condition.
\end{proof}

\begin{cor}
If $\Omega$ is finite and $g$ has period $N$, every bounded integral solution of $F(U)a=g$ has period dividing $\operatorname{lcm}(N,M)$ in the sense that this common multiple is a period, where $M$ is as in the proof.
\end{cor}
\begin{proof}
Choose a rational particular solution of period $N$ by averaging and rational elimination as in Section~\ref{alt}. Clear denominators in its difference with the given solution. The resulting bounded homogeneous array has period $M$. Divide back and add the particular solution.
\end{proof}

\section{Examples and sharp distinctions}
\subsection{A signed convolution with a unique rational answer}
Take the operator $2+U$ in one dimension and the target $1$. The rational constant $1/3$ solves the equation. A homogeneous solution satisfies $a(v+1)=-2a(v)$ and boundedness forces zero. Thus there is no bounded integer solution. The torsion zero set is empty and $\J=R$, so the single observation $1\in R$ already detects the obstruction in Theorem~\ref{character}. More generally the attainable constant targets are exactly $3\Z$.

For targets of period $N$ write $a_{i+1}=g_i-2a_i$. Iteration yields
\eq{a_N=(-2)^N a_0+\sum_{j=0}^{N-1}(-2)^{N-1-j}g_j.}
The unique periodic rational solution is integral exactly when
\eq{1-(-2)^N\ \Big|\ \sum_{j=0}^{N-1}(-2)^{N-1-j}g_j.}
Indeed this gives an integer initial value and the recurrence propagates integrality throughout the cell. Uniqueness among bounded solutions follows by taking differences. The index of this target subgroup is $|1-(-2)^N|$, since the coefficient of $g_{N-1}$ in the congruence is one. This exhibits exponentially growing indices for a single fixed operator as the input period grows.

\subsection{An exact period jump}
Fix $l\geq2$ and consider
\eq{\sum_{i=0}^{l-1} a(v+i)=k.}
Subtract consecutive equations. Every solution has period $l$. Conversely an arbitrary integer $l$-tuple summing to $k$ gives a solution by repetition. For another candidate period $b$, the two periods together force period $h=\gcd(l,b)$ by Bezout's identity. Its cell sum must satisfy
\eq{\frac{l}{h}\sum_{i=0}^{h-1}a(i)=k.}
This condition is sufficient by assigning all the required sum to one residue. Hence $b$ works for every $k$ exactly when $l\mid b$. For a fixed $k$ the least positive period attainable is $l/\gcd(l,k)$, with $\gcd(l,0)=l$. Indeed the displayed divisibility is equivalent prime by prime to $l/\gcd(l,k)\mid b$.

The rational constant $k/l$ highlights the arithmetic. At a torsion zero of the kernel, every nontrivial $l$-th root is allowed as a correction frequency. The value $k=1$ can require the full period $l$ even though the input cell has one site. Thus there is no period bound in terms of the dimension, number of entries and input period alone.

\subsection{A two-dimensional system with unrestricted growth in the closure}
Consider the equation
\eq{(U_1-1)(U_2-1)a=0}
on $\Z^2$. Its full integer solution space consists of
\eq{a(i,j)=u(i)+v(j)}
with arbitrary integer sequences $u,v$. To see this, the first difference in the second direction is independent of the first coordinate. Sum these differences from zero to $j$, reversing the sum for negative $j$. One obtains
\eq{a(i,j)=a(i,0)+a(0,j)-a(0,0).}
In particular when $a$ is bounded the sequences can be chosen bounded.

On the square $[-R,R]^2$ this formula is a complete list of consistency equations for a given patch. Repeat both resulting intervals of length $2R+1$ to obtain a common period $2R+1$. This is minimal for the family of all patches because the first axis can be assigned $2R+1$ distinct values. A smaller period would repeat some value there. The rational dimension of the patch space is $4R+1$, also obtained from Proposition~\ref{dimension} on the cell of side $2R+1$, where the frequency set consists of two coordinate lines meeting in one point.

The function $a(i,j)=i$ belongs to the closure of the periodic integer solutions by this explicit extension. It is unbounded. On the other hand $a(i,j)=i$ solves $(U_1-1)^2a=0$ too, but cannot lie in the periodic closure for that equation. By Lemma~\ref{boundedpower} all its bounded solutions are constant along the first direction. The two examples distinguish unbounded solutions that are visible in the closure from those arising only from a repeated factor.

\subsection{Generic kernels and local conservation}
Take a pair of integer arrays $(u,v)$ on $\Z^2$ satisfying
\eq{(U_1-1)u+(U_2-1)v=0.}
The generic kernel has dimension one and jumps to two at the identity. Proposition~\ref{dimension} gives $b^2+1$ degrees of freedom on a cell of side $b$. For this example one can obtain a direct geometric interpolation bound.

Set $\Delta_i=U_i-1$. There is an integer potential $p$ with
\eq{\Delta_2 p=u,\qquad\Delta_1 p=-v.}
Indeed put $p(0,0)=0$ and integrate the prescribed increments along a horizontal path on the first axis and then along a vertical path. The vertical increments hold by definition. For a horizontal step at height $j$ the difference from the increment at height zero is the signed sum of $\Delta_1u$ up to that height. The equation turns this into the negative change of $v$, as required.

To match both arrays on $[-R,R]^2$, retain $p$ on $[-R,R+1]^2$ and repeat it with period $2R+2$. Taking the indicated differences of the periodic potential gives the desired arrays. All equations hold even across the seam by commutativity of the two shifts. For a bounded input of norm at most $H$ the selected potential has absolute value at most $2(R+1)H$, hence the new arrays have norm at most $4(R+1)H$.

The argument does not assert that the initial potential is bounded. The constant pair $(1,0)$ would require a vertical increment of one forever. Nor does it assert that all periodic pairs arise from periodic potentials. A periodic potential has zero sum of its increments on every cyclic line. The construction is possible because that global sum is free to change outside the marked square.

\section{Growth of the number of independent observations}
The frequency count in Proposition~\ref{dimension} is a determinantal application of classical torsion counting, see Hironaka \cite{hironaka}. A window has a different geometry from a period cell. Distinct monomials can have identical images on some of the cosets and linearly dependent images across the different summands. Nevertheless the maximal dimension of the frequency cosets controls the growth rate in a box, with two-sided bounds independent of its side length.

Suppose $\Omega$ is nonempty and let $j$ be the greatest dimension of a coset in the computed cover of $V_{n-1}$ on torsion points. Let $p_F(R)$ denote the rank of the lattice of attainable integer patches on $W_R$. Define $m_F(R)$ to be the least positive scalar period working for all such patches.

\begin{thm}\label{growth}
There exist computable positive constants $c,C$ such that for $R\geq1$,
\eq{cR^j\le p_F(R)\le CR^j.}
If $j>0$, there is a computable $c'>0$ with $m_F(R)\ge c'R$.
\end{thm}
\begin{proof}
Every coset used for the determinant map has dimension at most $j$. Indeed its torsion points lie in the cover of $V_{n-1}$, so the coset itself lies in that finite union by density. Irreducibility places it inside one member. In a summand with $k$ free variables, the images of the rows $x^v e_i$ are products of a fixed Laurent polynomial $\theta(e_i)$ in that summand with a root of unity and a monomial whose exponent is an integral linear function of $v$. If $|v|_\infty\le R$, every resulting exponent lies in a box of radius $aR+b$, where $a$ is a maximum absolute row sum of the exponent map and $b$ bounds the fixed supports. There are at most
\eq{\varphi(h)(2aR+2b+1)^k}
additive basis positions in this box. Summing over the finitely many summands bounds the rational rank of the observed elements by $CR^j$. This equals the patch rank by \eqref{lattice}.

For a lower bound choose a coset of dimension $j$ with order parameter $h$. For every multiple $l$ of $h$ it contains $l^j$ points of $\mu_l^d$. Thus $d_F(l)\ge l^j$. If $l\le 2R+1$, the box contains representatives of all residues of the $l$-cell. Restriction to it is injective on $l$-periodic solutions. For $2R+1\ge 2h$ choose the largest multiple of $h$ at most $2R+1$, which is at least $R$. For the remaining finitely many $R$ the patch rank is at least one. Indeed a nonzero periodic solution exists by the dimension formula at $h$, and a translate is nonzero at the origin. This gives a computable positive $c$.

Finally $d_F(l)\le C_1 l^j$ for every $l$ by counting all points of the coset cover with multiplicity at most $n$ per listed coset. The entire patch lattice is an image of the solutions on the $m_F(R)$-cell. Hence
\eq{cR^j\le p_F(R)\le C_1 m_F(R)^j.}
Taking $j$-th roots for $j>0$ proves the last assertion.
\end{proof}

\subsection{An upper bound when the image splits}
The lower bound is sharp in some substantial families. Suppose that the embedding $A\subset B$ constructed above admits an $R$-linear retraction $\tau:B\to A$. More generally suppose that $B/A$ has no additive torsion. For the latter hypothesis $D/S$ is trivial for every window, being a finite subgroup of $B/A$. A retraction implies this hypothesis since the quotient identifies with a subgroup of the additively free group $B$.

\begin{prop}
Under the torsion-free quotient hypothesis, there is a computable $C_2$ such that $m_F(R)\le C_2(R+1)$.
\end{prop}
\begin{proof}
In Theorem~\ref{interp} take $Q=0$ because $D=S$. It suffices that the selected basis positions remain distinct on the period cell and all fixed orders divide the period. The support estimate in Theorem~\ref{growth} shows that a multiple of $h_0$ strictly greater than twice the maximum of the finitely many radii $aR+b$ suffices. Taking the smallest such multiple gives the claim. For zero image the period one works.
\end{proof}

The same argument works if the additive torsion subgroup of $B/A$ is finite. One finite quotient then preserves all its elements by Lemma~\ref{separate}. The extra factor in the period bound can be fixed before receiving the window. This gives a linear bound, effective given a separating quotient for that subgroup. Finiteness of the entire torsion subgroup is only sufficient. Individual windows might require much smaller quotients even if their union meets infinitely many torsion classes.

\subsection{Simultaneous interpolation on separated sets}
The support computation also has an application to combining patches. An individual extension theorem starts with one configuration that already contains all the marked values. We now ask when patches taken from different configurations can be combined. The geometry relevant to this question is measured in each of the free exponent lattices, since translating a window in a fixed-coordinate direction can leave its observations dependent.

For each summand $\nu$ in $B$, let $D_\nu(W)$ be the union of the free exponent supports of
\eq{\theta_\nu(x^v e_i),\qquad(i,v)\in W.}
Thus the powers of the fixed roots are treated as coefficients. For a zero dimensional summand the only possible exponent is zero. A nonzero contribution to this summand from two windows prevents the separation condition below.

\begin{prop}\label{glue}
Suppose $B/A$ has no additive torsion. Let $W_1,\ldots,W_t$ be windows such that in each summand the sets $D_\nu(W_l)$ are pairwise disjoint. For each $l$ choose a bounded integer solution of the homogeneous system. There is a single periodic integer solution agreeing with the $l$-th solution on $W_l$ for every $l$. The period can be bounded by a computable constant times one plus the diameter of the union of the site sets, independently of their values and of $t$.
\end{prop}
\begin{proof}
Write $H_l$ for the additive span of the observed elements of $A$ in the $l$-th window and $D_l$ for its saturation in $B$. The coordinate groups supporting these spans are disjoint direct summands in the additive basis of $B$. Hence
\eq{B\cap\operatorname{span}_{\Q}\big(\sum_l H_l\big)
 =\bigoplus_l D_l.}
Indeed the projection onto each support block is integral and extracts the corresponding rational summand. Additive torsion-freeness of $B/A$ implies $D_l\subseteq A$. The given solutions induce functionals on $A$ by Theorem~\ref{point}. Restrict the $l$-th to $D_l$ and add on the direct sum. Theorem~\ref{interp} now gives a periodic functional recovering all values. The support bound follows by translating all windows by the same vector to put one marked site at zero and applying the argument of Proposition~15.2. A common translation shifts the exponent sets by the same vector in each summand and multiplies by a unit there, so disjointness is preserved. For empty union take the zero solution.
\end{proof}

\begin{ex}
For the equation $(U_1-1)a=0$ in two dimensions the arrays are arbitrary functions of the second coordinate alone. Two horizontal intervals in the same row, however far apart, cannot carry different constant values. Distinct rows can be assigned independently. The determinant map here can be taken to be evaluation at $x_1=1$ with the second variable free. Its image is the whole Laurent ring in the second variable, and the exponent sets are precisely the sets of row indices. Thus the separation condition gives the exact criterion for unrestricted combination of individually attainable patches in this example.
\end{ex}

\subsection{What remains without the torsion hypothesis}
Without the hypothesis we can still give a uniform multiplier for combining any fixed list of separated windows. Let $H=\sum H_l$, $D=\bigoplus D_l$ and let $e$ be the exponent of $D/H$, with $e=1$ for the trivial group. The prescribed functionals restrict to $H_l$ and define a functional $\psi$ on their direct sum $H$. For $d\in D$ put
\eq{\lambda(d)=\psi(ed).}
This is an integer functional on $D$ whose restriction to $H$ is $e\psi$. It extends to an integer functional on $B_M$ as soon as the finite support coordinates remain part of a basis, by Lemma~\ref{sat}. Hence one can realize the simultaneously scaled observations even with the linear period bound. No finite quotient of $B/A$ is needed for this scaled assertion.

One can also compute the smallest positive multiplier that works for all choices of the patches on the given separated windows. Compute the individual lattices $L_l$ and their joint image $L'$ in $\bigoplus_l L_l$ using Theorem~\ref{observations} with the observations listed in blocks. The preceding construction shows that
\eq{e\bigoplus_l L_l\subseteq L'\subseteq\bigoplus_l L_l.}
The exponent of the finite quotient by $L'$ is exactly the desired multiplier and follows by Smith reduction. The common period for this optimal multiplier is supplied by the joint interpolation theorem. This last period need not be the one given by the simpler scaled construction.

\subsection{Questions for quantitative interpolation}
Two issues remain after these bounds. First, is $m_F(R)=O_F(R+1)$ for every fixed matrix? The support estimates reduce a sufficient approach to bounding the action orders needed to preserve the finite groups $D/S$ associated with the boxes. Simply bounding their cardinalities may be inefficient, since a large elementary abelian group can carry an action of small order.

Second, for which systems is there a constant $C_F$ such that every bounded solution of norm $H$ admits an extension of each of its finite restrictions with norm at most $C_F H$, with no restriction on the new period? The estimate of Theorem~\ref{main} depends on the window. In the mixed difference example one can use $3H$ by the explicit axis formula. In the conservation example the potential construction grows with the diameter. Neither calculation establishes a general bound. These questions concern signed interpolation, with no request for preservation of an indicator alphabet.

\end{document}